\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Catching the centroid},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{softblue}{RGB}{226,235,243}
\definecolor{rust}{RGB}{153,70,45}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\eps}{\varepsilon}
\newcommand{\lz}{\lambda_0}
\newcommand{\ez}{\varepsilon_0}

\title{Catching the centroid}
\author{Vamshi Jandhyala}
\date{28 December 2026. Preprint, version 2; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Choose two random points in a planar convex region and draw the circle that has them as the ends of a diameter.
How likely is the circle to contain the centroid? For a disc or a square the answer is $1/2$, and for an equilateral
triangle it is $\frac13+\frac16\ln 3\approx 0.5164$. A question on Mathematics Stack Exchange asked for the best convex
shape, and the answers there conjectured that it is the equilateral triangle. We prove this. The bound holds
for every interior point of the region in place of the centroid, and equality occurs only for the centre of an equilateral
triangle. The proof compares a best region with its reflection in the marked point. This shows that a best region is
a polygon with an odd number of sides, and a determinant inequality leaves only triangles. For triangles the
theorem is reduced to five equations in four unknowns, which are settled by a computation in interval arithmetic.
\end{abstract}

\section{A circle on a random diameter}

Let $K$ be a convex region in the plane, by which we mean a compact convex set with interior points, and let $c$ be an interior point of $K$. Pick two points $X$ and $Y$
independently and uniformly in $K$, and draw the circle with diameter $XY$. Write $P(K,c)$ for the probability that the
circle surrounds $c$, where a point on the circle counts as surrounded.

By a theorem of Euclid (III.31), $c$ lies inside or on the circle exactly when the angle $XcY$ is at least a right angle, that is, when
$(X-c)\cdot(Y-c)\le 0$. Hold $X$ fixed. The good positions for $Y$ are the points of $K$ on the far side of the line through $c$
perpendicular to $cX$, the shaded region in Figure~\ref{fig:setup}. If $K$ is a square and $c$ its centre, this line halves the area
whatever $X$ is, so $P=\frac12$. The same holds whenever $K$ is symmetric about $c$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\draw[fill=softblue,draw=none] (-0.5944,1.6133) -- (-1.1000,1.9053) -- (-1.1000,-1.9053) -- (0.3859,-1.0474) -- cycle;
\draw[thick,inkblue] (2.2000,0.0000) -- (-1.1000,1.9053) -- (-1.1000,-1.9053) -- cycle;
\draw[gray,dashed] (0.899,-2.440) -- (-0.899,2.440);
\draw[rust,thick] (0.2282,-0.0357) circle (1.0294);
\draw[rust] (1.1495,0.4235) -- (-0.6930,-0.4950);
\draw[gray] (0,0) -- (1.1495,0.4235) (0,0) -- (-0.6930,-0.4950);
\fill (0,0) circle (1.5pt) node[above left=1pt] {$G$};
\fill[rust] (1.1495,0.4235) circle (1.6pt) node[right=2pt] {$X$};
\fill[rust] (-0.6930,-0.4950) circle (1.6pt) node[below=2pt] {$Y$};
\end{tikzpicture}
\caption{Once $X$ is chosen, the circle on $XY$ surrounds the marked point, here the centroid $G$, exactly when $Y$ lies in the
shaded part of $K$, beyond the line through $G$ perpendicular to $GX$.}
\label{fig:setup}
\end{figure}

For the centre of an equilateral triangle the shaded part is not always half. Dan asked on Mathematics Stack Exchange~\cite{MSE} which convex shape is best,
leaving the choice of the centre $c$ open, with the centroid as the default, and computed that the probability is
\[
\lz=\frac13+\frac{\ln 3}{6}=0.516435\ldots .
\]
In the answers, Bolker conjectured that no convex region does better, and observed that without convexity the
probability can approach $2/3$. Pezzuti Dyer wrote the probability as a double integral in polar coordinates, for an arbitrary point $c$; this is formula~\eqref{eq:Pa} below.
David~K and Marco argued for the triangle among regular polygons, and David~K compared the triangle with the hexagon $K\cap(-K)$, on which the probability is $\frac12$. Version~1 of this note gave the bound $14/27=0.5185\ldots$ for the centroid. Here is the sharp result.

\begin{theorem}\label{thm:main}
For every planar convex region $K$ and every interior point $c$ of $K$,
\[P(K,c)\le \frac13+\frac{\ln 3}{6},\]
with equality if and only if $K$ is an equilateral triangle and $c$ is its centre.
\end{theorem}

In statistics, $P(K,c)$ is the \emph{spherical depth} of $c$ with respect to the uniform distribution on $K$; the notion is due to Elmore, Hettmansperger and
Xuan~\cite{EHX}. Rabinowitz~\cite{Rab} recently found a closed formula for the incentre of a triangle, and deduced the bound of Theorem~\ref{thm:main} in that case, with equality only for the equilateral triangle.
He also proves, for an arbitrary interior point of a convex polygon, that the random points may be replaced by random points on the boundary, with density $d_i/(2A)$ with respect to length on the $i$th side, where $d_i$ is the distance from the point to the line of this side and $A$ the area
\cite[Theorem~2.1 and Corollary~2.4]{Rab}. We use this fact in~\eqref{eq:PE}. His maximum \cite[Theorem~4.6]{Rab} concerns one point of each triangle.

\paragraph{How the proof goes.} Take a region $K$ with marked point at the origin for which the probability is as large as possible, and look at $K$ together with its
reflection $-K$. At a corner of $K$ the far side must hold more than $51.6\%$ of the area, or it would pay to cut the corner off. At a corner of $-K$ the opposite is true. So corners
of $K$ and corners of $-K$ keep a fixed distance from each other, the two boundaries cross only finitely often, and a count of
crossings shows that $K$ is a polygon with an odd number $m$ of sides whose corners stick out of $-K$ one at a time
(Section~\ref{sec:structure}). The same count shows that each of these $m$ protruding corners contains more than $3.28\%$ of the area. For $m\ge5$ there is
no room for that (Section~\ref{sec:five}), so $K$ is a triangle. Triangles form a family with four parameters, and this
family is treated in Section~\ref{sec:triangles}. The last step uses a computer.

\section{Directions and small changes}\label{sec:directions}

Put $c$ at the origin and write $P(K)$ for $P(K,0)$. Let $A=\abs K$ be the area and $r(\theta)$ the distance from the origin to the boundary of $K$ in the direction
$\theta$. The direction of a random point of $K$ has density
\[
\rho(\theta)=\frac{r(\theta)^2}{2A}.
\]
For a point $x\neq0$ in the direction $\theta$, let $a(\theta)$ be the probability that $x\cdot Y\le0$. We also write $a(x)$. Then
\begin{equation}\label{eq:Pa}
a(\theta)=\int_{\theta+\pi/2}^{\theta+3\pi/2}\rho,\qquad P(K)=\int_0^{2\pi}\rho\,a ,\qquad a(\theta+\pi)=1-a(\theta).
\end{equation}
Put $b=a-\frac12$ and $E(\theta)=\rho(\theta)-\rho(\theta+\pi)$. The function $r$ is continuous, so $b$ is continuously differentiable, and
\begin{equation}\label{eq:bprime}
b(\theta+\pi)=-b(\theta),\qquad E(\theta+\pi)=-E(\theta),\qquad b'(\theta)=E\bigl(\theta-\tfrac{\pi}{2}\bigr).
\end{equation}
The distance from the origin to the boundary of $-K$ in the direction $\theta$ is $r(\theta+\pi)$. So $E(\theta)>0$ means that in the direction $\theta$ the boundary of $K$ lies
beyond the boundary of $-K$.

\paragraph{Small changes.} Let $\lambda=P(K)$ and $f=a-\lambda$. Let $K'$ be another convex region with $0$ in its interior, and let $\delta$ be the difference of the indicator functions
of $K'$ and $K$. Expanding the double integral of $\mathbf 1[x\cdot y\le0]-\lambda$ over $K'\times K'$ gives
\begin{equation}\label{eq:var}
\abs{K'}^2\bigl(P(K')-\lambda\bigr)=2A\int f\,\delta+R,\qquad \abs{R}\le\Bigl(\int\abs\delta\Bigr)^2 .
\end{equation}
So if $K$ is a maximiser, a change that affects a small area cannot have $\int f\delta$ positive to first order.

\begin{lemma}\label{lem:exist}
Among all convex regions with $0$ in the interior there is one for which $P$ is largest.
\end{lemma}
\begin{proof}
The equilateral triangle about its centre has $P=\lz>\frac12$ (Section~\ref{sec:triangles}). Take regions $K_j$ with $P(K_j)$ tending to the supremum. Scaling and rotating changes
nothing, so we may assume that $(1,0)\in K_j$ and that no point of $K_j$ is further than $1$ from the origin. By Blaschke's selection theorem
\cite[Section~1.8]{Sch} we may assume that $K_j$ converges to a compact convex set $L$, which contains $0$ and $(1,0)$.

If $0$ is an interior point of $L$, then $P(L)$ is the supremum by continuity. Otherwise we show that $\limsup P(K_j)\le\frac12$, which is impossible.
Suppose first that $L$ has positive area and $0$ is on its boundary. Then $L$ lies in a half-plane bounded by a line through $0$. If two points $x,y$ of $L$ satisfy $x\cdot y<0$, they lie on
different sides of the normal to this line at $0$. If the two sides have shares $p$ and $1-p$ of the area, then $\lim P(K_j)\le 2p(1-p)\le\frac12$.
Suppose now that $L$ is a segment, and let $h_j$ be the largest value of $\abs{y}$ for a point $(x,y)$ of $K_j$, so that $h_j\to0$. As $K_j$ contains $0$, $(1,0)$ and a point at height $\pm h_j$,
its area is at least $h_j/2$. Its part in the strip $\abs{x}\le h_j$ has area at most $4h_j^2$, hence a share of at most $8h_j$. Outside the strip two points whose first coordinates have the same sign have positive inner
product. So $P(K_j)\le\frac12+16h_j$.
\end{proof}

\section{The shape of a best region}\label{sec:structure}

From now on $K$ is a region for which $P$ is largest, $\lambda=P(K)$ and $\eps=\lambda-\frac12$. We have $\eps\ge\ez$, where
\[\ez=\lz-\tfrac12=0.016435\ldots.\]
As above $f=a-\lambda=b-\eps$. We identify points of the boundary of $K$ with their directions. An \emph{edge} is a maximal segment of positive length in the boundary.

\begin{lemma}\label{lem:local}
\begin{enumerate}
\item[(i)] $f\ge0$ at every extreme point of $K$.
\item[(ii)] $f=0$ at every extreme point that is not an end of two edges.
\item[(iii)] On an edge, either $f$ is identically $0$, or $f$ is negative somewhere in its interior.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $x$ be an exposed point, that is, a point where some line meets $K$ only in $x$. Moving this line a little into $K$ cuts off a small cap, and the caps shrink to $x$. If $f(x)<0$, then by \eqref{eq:var} removing a small cap would increase $P$. So
$f\ge0$ at exposed points. These are dense in the set of extreme points by Straszewicz's theorem \cite[Section~1.4]{Sch}, and $f$ is continuous.

(ii) If $x$ is not an end of an edge, let $p$ tend to $x$ from outside $K$. If $x$ is an end of just one edge, let $p$ tend to $x$ on the line of this edge, beyond $x$. In both cases the part of the convex hull of $K\cup\{p\}$ outside
$K$ shrinks to $x$. Otherwise there are added points $q_j$, for a sequence $p_j\to x$, that tend to a point $q\ne x$. Each $q_j$ lies on a segment from $p_j$ to a point of $K$. As $q_j\notin K$ and $K$ is convex,
no point of the segment $p_jq_j$ is in $K$. So every point of the segment $xq$ is a limit of points outside $K$, and $xq$ lies in the boundary of $K$. This is impossible if $x$ is not an end of an edge. If $x$ is an end of just one edge, let $q'$ be the midpoint of $xq$.
It is an interior point of this edge, and it is the limit of the midpoints of $p_jq_j$, which are not in $K$. But these midpoints are in the convex hull of $K\cup\{p_j\}$, which does not go beyond the line of the edge, and close to $q'$ every point on that side of the line
belongs to $K$. By \eqref{eq:var}, $f(x)\le0$. Now use (i).

(iii) Let the edge be $[0,L]\times\{0\}$ with $K$ below it, let $0<s<L$, and take $p=(s,t)$ with $t\to0$ from above. The convex hull of $K\cup\{p\}$ contains the triangle $T_t$ over the edge with apex $p$. The rest of what is added has area $o(t)$. To see this, let $(u,-v)$
be a point where a segment from $p$ first meets $K$. As $t\to0$ these points approach the edge uniformly. If $u>L$, the segment crosses the line of the edge at a point $(x_0,0)$ with $L\le x_0\le u$, and so $v=t(u-x_0)/(x_0-s)\le t(u-L)/(L-s)=o(t)$; the case
$u<0$ is the same. So what is added above the line of the edge, apart from $T_t$, lies in two triangles of height $t$ whose bases have length $o(1)$, and what is added below this line lies over two intervals of length $o(1)$ and has depth $o(t)$. Divide \eqref{eq:var} by $t$ and let $t\to0$. We obtain $\int_0^L f\tau\le0$, where $\tau$ is the tent function on the edge with $\tau(s)=1$ and
$\tau=0$ at the ends. As $\tau>0$ inside the edge, $f$ cannot be nonnegative on the edge unless it vanishes there.
\end{proof}

Call an edge \emph{flat} if $f=0$ on it, and \emph{active} otherwise. The next proposition says that all edges are active and that there is nothing else on the boundary.

\begin{proposition}\label{prop:structure}
$K$ is a polygon with an odd number $m$ of vertices, all its edges are active, and $a\ge\lambda$ at its vertices. The set $K\setminus(-K)$ has exactly $m$ components. Each of them is a triangle, without its base, that contains one vertex of $K$ and is cut off from $K$
by the line of an edge of $-K$. Each has area at least $2\eps A$.
\end{proposition}

\begin{proof}
\emph{Step 1: $E$ changes sign finitely often.} Consider a maximal arc of directions on which $E>0$. There the boundary of $K$ contains an extreme point of $K$, since otherwise it would be a segment with both ends in $-K$, and would lie in $-K$.
In the same way, a maximal arc on which $E<0$ contains an extreme point of $-K$. By Lemma~\ref{lem:local}(i), $b\ge\eps$ at the extreme points of $K$, and so $b\le-\eps$ at the extreme points of $-K$ by \eqref{eq:bprime}. The function $b$ has a bounded
derivative, so the directions of an extreme point of $K$ and an extreme point of $-K$ differ by at least some $d>0$ that does not depend on the points. Hence arcs with $E>0$ and arcs with $E<0$ can alternate only finitely often around the circle.

If $E$ were identically $0$, then $b$ would be constant, hence $0$ by \eqref{eq:bprime}, and $P(K)=\frac12$. So there is a number $k\ge1$ such that the circle divides into $k$ arcs with $E\ge0$ and $k$ arcs with $E\le0$, in alternating order, with $E$ not identically
zero on any of them. We call them positive and negative blocks. In each positive block choose an extreme point $x_i$ of $K$ with $E(x_i)>0$, where $x_1,\dots,x_k$ are in cyclic order.

\emph{Step 2: there are at most $k$ active edges.} Each active edge contains an interior point with $f<0$, and $f\ge0$ at its ends. So for any $n$ active edges, the $n$ chosen points with $f<0$ are separated by points with $f\ge0$, and $f'$ changes sign at least
$2n$ times around the circle. By \eqref{eq:bprime}, $f'(\theta)=E(\theta-\pi/2)$ changes sign $2k$ times. So $n\le k$.

\emph{Step 3: arcs without active edges.} Suppose that $y\ne z$ are extreme points of $K$ and that the boundary arc $[y,z]$ contains no active edge. Then $f=0$ on $[y,z]$, by the definition of flat edges and by Lemma~\ref{lem:local}(ii); an end of two
edges in $[y,z]$ is an end of a flat edge in $[y,z]$. So $b=-\eps$ on the opposite arc, and by Lemma~\ref{lem:local}(i) there is no extreme point of $K$ on this opposite arc or near it. In other words, the boundary of $-K$ along a neighbourhood of $[y,z]$ lies on one line $\ell$. This line supports $-K$, and since $0$ is inside
$-K$, the arc $[y,z]$ spans an angle less than $\pi$.

\emph{Step 4: there are exactly $k$ active edges, one between any two consecutive $x_i$.} If $k=1$, there is an active edge, since otherwise $f=0$ everywhere and $b=\eps$ would be constant. Let $k\ge2$ and suppose that there is no active edge between $x_i$ and $x_{i+1}$. By Step~3 the boundary of $-K$ along $[x_i,x_{i+1}]$ lies on a line
$\ell$, and $x_i$ and $x_{i+1}$ lie strictly beyond $\ell$. Then so does the segment $x_ix_{i+1}$, and so does the boundary of $K$ between $x_i$ and $x_{i+1}$, which is at least as far from the origin. Hence $E>0$ on the whole arc. But the arc contains a negative block. So there is an active edge between any two
consecutive $x_i$, and by Step~2 there is exactly one, and no others.

\emph{Step 5: $E$ does not vanish on an arc.} Suppose that it does, and let $R$ be a maximal closed arc of positive length on which $E=0$, and $y$ an end of $R$. Then $y$ is an extreme point of $K$ or of $-K$. Otherwise both boundaries are straight near $y$; they agree on one side of $y$, so they agree
on both sides, and $R$ is not maximal. If necessary we replace $R$ and $y$ by $-R$ and $-y$, and so we may assume that $y$ is an extreme point of $K$. As $E(y)=0$, the point $y$ lies strictly between two consecutive points $x_i$ and $x_{i+1}$ (or, if $k=1$, it is different from $x_1$, and we go round from $x_1$ to $x_1$).

We claim that there is an active edge between $x_i$ and $y$. If not, then by Step~3 the boundary of $-K$ near $y$ lies on a line $\ell$ that supports $-K$, and $x_i$ lies strictly beyond $\ell$. Along $R$ near $y$ the two boundaries agree, so the boundary of $K$ contains a segment of $\ell$, and $\ell$
supports $K$ too, with $K$ on the same side as the origin. This contradicts the position of $x_i$. In the same way there is an active edge between $y$ and $x_{i+1}$. These are two different active edges between $x_i$ and $x_{i+1}$, which contradicts Step~4.

\emph{Step 6: $K$ is a polygon.} Remove the interiors of the $k$ active edges from the boundary. Finitely many closed arcs remain. If one of them had positive length, then $f=0$ on it, by Lemma~\ref{lem:local}(ii) and the definition of flat edges, and $E=0$ on a quarter-turned arc by \eqref{eq:bprime}, against Step~5. So only points
remain, and $K$ is a polygon with $m=k$ edges, all active. By Lemma~\ref{lem:local}(i), $a\ge\lambda$ at the vertices.

\emph{Step 7: the caps.} The $2m$ blocks are exchanged by the half turn, and positive blocks go to negative ones. So a half turn moves each block past $m$ blocks to one of the other sign, and $m$ is odd. Each maximal arc with $E>0$ contains a vertex of $K$. There are $m$ vertices and $m$ positive blocks, so each positive block has exactly one such arc and
one vertex. All vertices of $K$ lie outside $-K$, therefore all vertices of $-K$ lie outside $K$. So the component of $K\setminus(-K)$ over a positive block is bounded by two edges of $K$ and a segment of one edge of $-K$.

By \eqref{eq:bprime} and Step~5, $b$ is strictly monotone on each of the $2m$ quarter-turned blocks. Between points with $f<0$ in neighbouring edges there is a vertex, where $b\ge\eps$. So each of the $m$ local maxima of $b$ is at least $\eps$, and by symmetry each local minimum is at most $-\eps$. For a positive block $I$ this gives
\[
2\eps\le\int_I E(\theta)\,d\theta=\frac1{2A}\int_I\bigl(r(\theta)^2-r(\theta+\pi)^2\bigr)d\theta ,
\]
and the right side is the area of the component over $I$, divided by $A$.
\end{proof}

\section{Five or more sides}\label{sec:five}

Figure~\ref{fig:hexagon} shows the caps of an equilateral triangle: there are three, each with $\frac19$ of the area. With more sides the caps are much smaller.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\draw[fill=rust!18,draw=none] (2.0000,0.0000) -- (-1.0000,1.7321) -- (-1.0000,-1.7321) -- cycle;
\draw[fill=softblue,draw=none] (-1.0000,-0.5774) -- (-0.0000,-1.1547) -- (1.0000,-0.5774) -- (1.0000,0.5774) -- (0.0000,1.1547) -- (-1.0000,0.5774) -- cycle;
\draw[thick,inkblue] (2.0000,0.0000) -- (-1.0000,1.7321) -- (-1.0000,-1.7321) -- cycle;
\draw[thick,inkblue,dashed] (-2.0000,-0.0000) -- (1.0000,-1.7321) -- (1.0000,1.7321) -- cycle;
\fill (0,0) circle (1.4pt);
\node at (1.360,0.000) {\small cap};
\node[inkblue] at (-0.750,1.832) {$K$};
\node[inkblue] at (-2.350,-0.000) {$-K$};
\end{tikzpicture}
\caption{An equilateral triangle $K$ and its reflection $-K$ in the centre (dashed). The caps of $K$ are the three triangles outside $-K$.}
\label{fig:hexagon}
\end{figure}

\begin{proposition}\label{prop:five}
Let $K$ be a polygon with an odd number $m\ge5$ of vertices, such that $K\setminus(-K)$ consists of $m$ triangles as in Proposition~\ref{prop:structure}. Then the smallest of them has area at most $\abs{K}/(10\varphi^3+5)=0.02111\ldots\abs{K}$, where
$\varphi=\frac{1+\sqrt5}2$. Equality holds for the regular pentagon about its centre.
\end{proposition}

Since $2\ez=0.03287\ldots$, Propositions~\ref{prop:structure} and~\ref{prop:five} show that a best region is a triangle.

\begin{proof}
The polygon $Z=K\cap(-K)$ is symmetric about $0$ and has $2m$ edges, which lie alternately on edges of $K$ and of $-K$. Let $u_1,\dots,u_{2m}$ be its edge vectors in cyclic order, so that $u_{i+m}=-u_i$, and write $[i,j]$ for the determinant of $u_i$ and $u_j$, with indices modulo $2m$. Then
$[i,j]>0$ for $i<j<i+m$. The cap over the $i$th edge of $Z$, which belongs to $K$ or to $-K$, is bounded by this edge and the extensions of its two neighbours. Its area is
\[
T_i=\frac{[i-1,i]\,[i,i+1]}{2\,[i-1,i+1]},\qquad T_{i+m}=T_i ,
\]
and
\begin{equation}\label{eq:areas}
\abs{Z}=\sum_{1\le i<j\le m}[i,j],\qquad \abs{K}=\abs{Z}+\sum_{i=1}^mT_i .
\end{equation}
Scale so that the smallest $T_i$ is $1$. For $1\le k\le m-1$ let $D_k$ be the geometric mean of $[i,i+k]$ over $1\le i\le m$. These means, their symmetry and the inequality for them below are due to Ogranovich~\cite[(2.9), Lemmas~2.6 and~2.8]{Ogr}, who used them for the ratio of the largest to the
smallest determinant. As $u_{i+m-k}=-u_{i-k}$, we have $[i,i+m-k]=[i-k,i]$ and so $D_{m-k}=D_k$. Multiplying the inequalities $T_i\ge1$ gives
\begin{equation}\label{eq:D1}
D_1^2\ge 2D_2 .
\end{equation}
The Pl\"ucker identity
\[
[i,i+k]\,[i+1,i+k+1]=[i,i+1]\,[i+k,i+k+1]+[i,i+k+1]\,[i+1,i+k]
\]
holds for $2\le k\le m-2$, and all its terms are positive. The geometric mean of sums of positive numbers is at least the sum of the geometric means, so
\[
D_k^2\ge D_1^2+D_{k-1}D_{k+1}\qquad(2\le k\le m-2).
\]
Put $r_k=D_k/D_1$, so that $r_k^2\ge1+r_{k-1}r_{k+1}$. Let $r_j$ be the smallest of $r_2,\dots,r_{m-2}$. If $2<j<m-2$, then $r_j^2\ge1+r_j^2$, which is absurd. So the smallest value is $r_2=r_{m-2}$, and in particular $r_3\ge r_2$. (For $m=5$ we have $r_3=r_2$.) As $r_1=1$, this gives $r_2^2\ge1+r_3\ge1+r_2$, that is,
$r_2\ge\varphi$.

By \eqref{eq:D1}, $D_1\ge2r_2\ge2\varphi$. Since $[i,j]=[j,i+m]$, the $2m$ determinants $[i,i+1]$ and $[i,i+2]$ with $1\le i\le m$ all occur in the first sum of \eqref{eq:areas}, and as $m\ge5$ they are different terms of it. By the inequality between arithmetic and geometric means,
\[
\abs{Z}\ge m(D_1+D_2)=mD_1(1+r_2)\ge 2m\varphi(1+\varphi)=2m\varphi^3\ge10\varphi^3 .
\]
Hence $\abs{K}\ge10\varphi^3+m\ge10\varphi^3+5$. For the regular pentagon all the inequalities are equalities.
\end{proof}

\section{Triangles}\label{sec:triangles}

Now let $K$ be a triangle with vertices $v_0,v_1,v_2$ for which $P$ is largest among all convex regions, and let $0=w_0v_0+w_1v_1+w_2v_2$ with $w_i>0$ and $w_0+w_1+w_2=1$. Let $E_k$ be the mean of $a$ over the edge opposite $v_k$, and $M_k=\int_0^1t\,a\,dt$ on the same edge, where $t\in[0,1]$ is the
uniform parameter. The triangle with base this edge and apex $0$ has share $w_k$ of the area, and $a$ depends only on the direction. So
\begin{equation}\label{eq:PE}
P(K)=w_0E_0+w_1E_1+w_2E_2 .
\end{equation}

\begin{lemma}\label{lem:conditions}
The triangle $K$ satisfies $P(K)\ge\lz$ and
\begin{enumerate}
\item[(a)] $E_0=E_1=E_2$ and $M_k=\frac12E_k$ for $k=0,1,2$;
\item[(b)] $(1-2w_i)^2\ge2\ez$ and $w_i<\frac12$, hence $0.1813<w_i<0.4094$, for $i=0,1,2$;
\item[(c)] $a(v_i)\ge\lz$ for $i=0,1,2$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), take coordinates in which the edge is $[0,L]\times\{0\}$ and $K$ lies below it. Let $g$ be an affine function on $\mathbb R$. For small $h$ of either sign, let $K_h$ be the triangle that the line $y=h\,g(x)$ forms with the lines of the other two edges. The difference $\delta$ of the indicator functions is
$\pm1$ between the graphs of $0$ and $hg$ over $[0,L]$, with the sign of $hg$, up to two pieces at the ends of area $O(h^2)$. Since $b$ has a bounded derivative, $f$ changes by $O(h)$ across this region. So \eqref{eq:var} gives
\[
\abs{K_h}^2\bigl(P(K_h)-\lambda\bigr)=2Ah\int_0^Lf(x,0)\,g(x)\,dx+O(h^2) .
\]
The left side is never positive, for either sign of $h$, so the integral is $0$. Taking $g=1$ and $g(x)=x$, we see that $a-\lambda$ is orthogonal to $1$ and to $t$ on each edge. So $E_k=\lambda$ and $M_k=\frac12\lambda$, which is (a).

For (b), note that the $i$th barycentric coordinate of $-x$ is $2w_i$ minus that of $x$. So the cap of $K$ at $v_i$ is the set where the $i$th coordinate exceeds $2w_i$, and its area is $(1-2w_i)^2A$. By Proposition~\ref{prop:structure} it is not empty and has area at least $2\ez A$. This gives the upper bound, and the lower bound follows from $w_i=1-w_j-w_k$. Part (c) is contained in
Proposition~\ref{prop:structure}.
\end{proof}

\begin{proposition}\label{prop:triangle}
A triangle that satisfies $P(K)\ge\lz$ and the conditions of Lemma~\ref{lem:conditions} is equilateral, $0$ is its centre, and $P(K)=\lz$.
\end{proposition}

The proof occupies the rest of this section.

\paragraph{Coordinates.} The number $P(K)$ depends only on $w$ and on the inner products $v_i\cdot v_j$ up to a common factor. For $\{i,j,k\}=\{0,1,2\}$ put $v_i\cdot v_j=-c_k/(w_iw_j)$. Since $\sum_jw_j\,v_i\cdot v_j=0$, we have $v_i\cdot v_i=(c_j+c_k)/w_i^2$.
We scale so that $c_0+c_1+c_2=1$, and number the vertices so that $c_0\le c_1\le c_2$. The matrix of the numbers $w_iw_j\,v_i\cdot v_j$ has zero row sums, and its other two eigenvalues have sum $2$ and product $3(c_0c_1+c_1c_2+c_2c_0)$. So $w$ and $c$ come from a triangle exactly when $c_0c_1+c_1c_2+c_2c_0>0$. This condition
gives $c_0^2+c_1^2+c_2^2<1$, and with $c_1^2+c_2^2\ge\frac12(1-c_0)^2$ we get
\[
-\tfrac13<c_0\le\tfrac13,\qquad 0<c_1\le\tfrac{1-c_0}2<\tfrac23 .
\]
The equilateral triangle about its centre is the point $w=c=(\frac13,\frac13,\frac13)$.

\paragraph{The function $a$ on an edge.} For a point $x$ of an edge let $p_l=x\cdot v_l$, so that $w_0p_0+w_1p_1+w_2p_2=0$. If $p_l$ has the opposite sign to $p_i$ and $p_j$, the line $x\cdot y=0$ cuts off the corner at $v_l$, with the share
\begin{equation}\label{eq:corner}
A_l=\frac{p_l^2}{(p_l-p_i)(p_l-p_j)}=w_i^2\frac{p_l-p_i}{p_l-p_j}+2w_iw_j+w_j^2\frac{p_l-p_j}{p_l-p_i}
\end{equation}
of the area; the second form uses $p_l=w_i(p_l-p_i)+w_j(p_l-p_j)$. Then $a(x)=A_l$ if $p_l<0$, and $a(x)=1-A_l$ if $p_l>0$. Along an edge the $p_l$ are affine functions of $t$, so each changes sign at most once. Not all three have the same sign.

If $c_0\ge0$, then on the edge from $v_i$ to $v_j$ we have $p_k\le0$, while $p_i$ goes from positive to nonpositive values and $p_j$ the other way. As $p_i,p_j$ are not both negative, $p_j$ vanishes first. So $a$ is $1-A_i$, $A_k$, $1-A_j$ in this order.
If $c_0\le0$, then $c_1,c_2>0$. On the edge from $v_1$ to $v_2$ we have $p_0<0$ and $p_1,p_2\ge0$, so $a=A_0$. On the edge from $v_o$ to $v_0$, where $\{o,t\}=\{1,2\}$, the products $p_t$ and $p_o$ start nonnegative and end negative, and $p_0$ goes from negative to positive. So $p_0$ vanishes between the
other two. Comparing the zeros of $p_t$ and $p_o$, one finds that $p_t$ vanishes before $p_o$ exactly when $c_0c_1+c_1c_2+c_2c_0>0$, which is the condition above. So $a$ is $A_0$, $1-A_o$, $A_t$, $1-A_0$ in this order. For $c_0=0$ both descriptions hold, with some parts of length zero.

On each part, \eqref{eq:corner} is a constant plus multiples of two quotients of affine functions, and the integrals of $a$ and $ta$ are combinations of the integrals
\[
\Phi_{pq}(z)=\int_0^1\frac{s^p(1-s)^q}{1+(z-1)s}\,ds,\qquad p,q\in\{0,1\},\ z>0 .
\]

\paragraph{The centre.} At $w=c=(\frac13,\frac13,\frac13)$ we have $v_i\cdot v_i=6$ and $v_i\cdot v_j=-3$. Dividing all lengths by $\sqrt3$ does not change $a$, so we may take $v_i\cdot v_i=2$ and $v_i\cdot v_j=-1$. On an edge the three products are $2-3t$, $3t-1$ and $-1$. By symmetry $M_k=\frac12E_k$, and
\begin{equation}\label{eq:centre}
E_k=2\int_0^{1/3}\Bigl(1-\frac{(2-3t)^2}{9(1-2t)(1-t)}\Bigr)dt+\int_{1/3}^{2/3}\frac{dt}{9t(1-t)}=\frac13+\frac{\ln3}6 .
\end{equation}
So (a) holds at the centre, and $P=\lz$ there, as Dan found.

\paragraph{The computation.} Condition (a) says that $F=0$, where
\[
F=\bigl(E_0-E_1,\;E_1-E_2,\;M_0-\tfrac12E_0,\;M_1-\tfrac12E_1,\;M_2-\tfrac12E_2\bigr)
\]
is a function of the four variables $w_0,w_1,c_0,c_1$. The program \texttt{triangle.cpp} starts from boxes that cover all points allowed by Lemma~\ref{lem:conditions}(b) and by the bounds on $c$. It discards a box if it can prove one of the following for all points of the box:
\begin{itemize}
\item the point is not allowed, because of the bounds on $w_2$, the order of the $c_i$ or the sign of $c_0c_1+c_1c_2+c_2c_0$;
\item $a(v_i)<\lz$ for some $i$, against (c);
\item $P<\lz$;
\item $F\ne0$, either because some component has no zero, or because $d\mapsto d-CF(d)$, for a suitable constant matrix $C$, maps the box to a set disjoint from it.
\end{itemize}
In the last test the image may also be used to shrink the box, as every zero of $F$ in the box is a fixed point of the map. A box that is not discarded is cut in two. 

\emph{Enclosures.} The functions $P$ and $F$ are enclosed by polynomials of degree two in the four variables, scaled to $[-1,1]^4$, together with a bound for the remainder. Products of such polynomials put all terms of degree three and four into the remainder. For a function $\Phi$ of one variable, the enclosure of $\Phi(z_0+h)$ is
$\Phi(z_0)+\Phi'(z_0)h+\frac12\Phi''(z_0)h^2$ with a remainder of at most $\abs h^3\max\abs{\Phi'''}/6$. For the reciprocal, the remainder is exactly $-h^3/(z_0^3(z_0+h))$. For $\Phi_{pq}$ it is bounded by means of
\[
D_n(z)=\frac{\abs{\Phi_{pq}^{(n)}(z)}}{n!}=\int_0^1\frac{s^{p+n}(1-s)^q}{(1+(z-1)s)^{n+1}}\,ds ,
\]
which is positive and decreasing in $z$, so that its extreme values on an interval are at the ends. For $z=1$ it is $\int_0^1s^{p+n}(1-s)^q\,ds$. For $z<1$ put $u=1-z$, $x=p+n+1$, $y=q+1$. Expanding in powers of $u$ gives a series of positive terms $\tau_j$, with
\[
\tau_0=\int_0^1s^{x-1}(1-s)^{y-1}ds,\qquad \frac{\tau_{j+1}}{\tau_j}=u\,\frac{(n+j+1)(x+j)}{(j+1)(x+y+j)}=u\Bigl(1+\frac{(n-y)j+nx-y}{(j+1)(x+y+j)}\Bigr) .
\]
For $z>1$ the substitution $s\mapsto1-s$ gives $z^{-n-1}$ times the same series with $u=1-1/z$ and with $x$ and $y$ exchanged. If $R$ is the larger of $u$ and the ratio at $j$, then no later ratio exceeds $R$. This is clear if the last numerator is never positive after $j$. If $n\le y$ and it is positive somewhere after $j$, then it is positive and
nonincreasing up to there, and the ratios decrease as long as they exceed $u$. If $n>y$, then $nx-y\ge n-y>0$, and differentiation shows that the ratios decrease. So if $R<1$, the terms from $\tau_{j+1}$ on add up to at most $\tau_{j+1}/(1-R)$.

\emph{Arithmetic.} The program assumes IEEE double precision with rounding to nearest. Every bound that is used to discard a box or to shrink it is rounded outwards, by moving each result to the next floating-point number. Ordinary rounding is used only for choices that do not affect validity: where a box is cut, the point around which it is expanded (its half-widths are then rounded up),
the matrix $C$, when a series is cut off (the bound for the tail is rounded up), and whether shrinking is worthwhile.

The method cannot discard the centre itself. In the box with $\abs{w_i-\frac13}\le\frac14\cdot10^{-5}$ and $\abs{c_i-\frac13}\le10^{-5}$ for $i=0,1$, the program proves instead that $F$ has at most one zero: for a constant matrix $C$, the derivative of $d\mapsto d-CF(d)$ has norm at most $0.641$ throughout the box, in the operator norm that belongs to $\max_i\abs{d_i}/\rho_i$ with $\rho=(\frac14,\frac14,1,1)$. By \eqref{eq:centre} this
zero is the centre.

\begin{table}[ht]
\centering
\begin{tabular}{lr}
\toprule
reason & boxes\\
\midrule
not allowed & $12\,590$\\
$a(v_i)<\lz$ at a vertex & $50\,816$\\
$P<\lz$ & $16\,428$\\
$F\neq0$ & $16\,623$\\
contained in the central box & $1$\\
\bottomrule
\end{tabular}
\caption{How the boxes were disposed of. In all $184\,848$ boxes were examined, including those that were cut in two or shrunk. None was left.}
\label{tab:boxes}
\end{table}

The program disposes of all boxes (Table~\ref{tab:boxes}). So the centre is the only point that satisfies the conditions, which proves Proposition~\ref{prop:triangle}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:exist} there is a region $K$ with $0$ in its interior for which $P$ is largest. By Propositions~\ref{prop:structure} and~\ref{prop:five} every such region is a triangle. By Lemma~\ref{lem:conditions} and Proposition~\ref{prop:triangle} it is equilateral, $0$ is its centre and $P(K)=\lz$.
\end{proof}

\section{A bound without a computer}\label{sec:hand}

For the centroid there is a short argument that comes within $0.0021$ of the sharp value. It was the main result of version~1 of this note. Let $c$ be the centroid $G$ of $K$, placed at the origin.

\begin{proposition}\label{prop:product}
Let $g(K)$ be the largest value of $\abs{b}$, and $s(K)=\abs{K\cap(-K)}/\abs{K}$. Then
\[
P(K)-\frac12=\frac12\int_0^{2\pi}E(\theta)\,b(\theta)\,d\theta,\qquad\text{and hence}\qquad \Bigl|P(K)-\frac12\Bigr|\le g(K)\bigl(1-s(K)\bigr).
\]
\end{proposition}
\begin{proof}
We have $P(K)-\frac12=\int\rho\,b$, as $\int\rho=1$. Averaging this integral with the one obtained from $\theta\mapsto\theta+\pi$ and using $b(\theta+\pi)=-b(\theta)$ gives the first formula. For the second, $\frac12\abs{x-y}=\frac12(x+y)-\min(x,y)$ for $x,y\ge0$, and the integral of $\min(\rho(\theta),\rho(\theta+\pi))$ over the circle
is the share $s(K)$ of $K\cap(-K)$ in the area of $K$. So $\frac12\int\abs{E}=1-s(K)$.
\end{proof}

Every line through the centroid leaves at least $\frac49$ of the area on each side. This is a theorem of Winternitz, recorded by Blaschke~\cite{Bla23}, which Gr\"unbaum~\cite[Theorem~2 and its proof]{Gru60} extended to all dimensions. So $g(K)\le\frac1{18}$. Stewart~\cite{Ste58} proved that $s(K)\ge\frac23$. Together they give
\[
\Bigl|P(K,G)-\frac12\Bigr|\le\frac1{54},\qquad P(K,G)\le\frac{14}{27}=0.5185\ldots,
\]
for every convex region. Both factors take their extreme values for every triangle, while $P$ itself depends on the shape of the triangle, so the product cannot give the sharp bound.

\section{Remarks}

\paragraph{Verification.} The program \texttt{triangle.cpp} takes about three minutes on one core. The folder \texttt{verify/triangle} also contains eight deliberately wrong variants of it (six fail its own checks, and two do not finish within a limit that the correct program respects), and an independent evaluation of $E_k$, $M_k$, $a(v_i)$ and $P$ straight from the definitions, with which the enclosures were compared.
Proposition~\ref{prop:product} and the bound $\frac{14}{27}$ are formalised in Lean~4 with Mathlib~\cite{mathlib}, for continuous periodic densities and with the theorems of Winternitz (in Gr\"unbaum's form) and Stewart as hypotheses. Theorem~\ref{thm:main} is not formalised. The search is run and checked by \texttt{run.py}. All files are at
\url{https://github.com/jvvk/mathematics/tree/main/catching-the-centroid}.

\paragraph{Open points.} It would be good to have a proof of Proposition~\ref{prop:triangle} by hand. In the other direction, the least possible value of $P$ for the centroid is not known to us, and neither is the sharp upper bound in higher dimensions, where the ball with diameter $XY$ takes the place of the circle.

\paragraph{Acknowledgements.} Dan asked the question, and Ethan Bolker, Franklin Pezzuti Dyer, Marco and David~K answered it on Mathematics Stack Exchange. Prepared with AI assistance.

\bigskip
\noindent Vamshi Jandhyala, London, UK.

\end{document}